\documentclass[11pt,a4paper]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=28mm,top=25mm,bottom=26mm]{geometry}
\usepackage{xcolor,needspace,booktabs}
\definecolor{ink}{HTML}{194560}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={A power saving for roots of quadratic congruences to prime moduli},
pdfauthor={Brice Pouly}]{hyperref}
\allowdisplaybreaks[1]
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\ind}{\mathbf 1}
\newcommand{\eps}{\varepsilon}
\newcommand{\subsect}[1]{\par\Needspace{3.5\baselineskip}\medskip\noindent\textbf{#1.}\enspace}
\newcommand{\arp}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{\detokenize{#1}}}}
\newcommand{\abs}[1]{\left|#1\right|}

\newcommand{\ov}{\overline}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cG}{\mathcal G}
\newcommand{\cI}{\mathcal I}

\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\cS}{\mathcal S}
\newcommand{\cY}{\mathcal Y}

\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PP}{\mathbb P}
\newcommand{\br}[2]{[#1,#2]_Q}

\newcommand{\ls}{\mathrel{\ll_\eps}}

\DeclareMathOperator{\lcm}{lcm}
\makeatletter
\renewcommand*\l@section{\vskip2.8pt\@dottedtocline{1}{0pt}{1.8em}}
\makeatother
\begin{document}
\begin{center}
{\LARGE\bfseries A power saving for roots of quadratic\\[3pt]
congruences to prime moduli\par}
\vspace{11pt}
{\large Brice Pouly\par}
\vspace{5pt}
{\small Research and writing with substantial assistance from OpenAI language models.\par}
\end{center}
\begin{abstract}
Let $F$ be a fixed integral quadratic polynomial with nonsquare
discriminant. For primes $N<p\le 2N$, count the roots $n$ of
$F$ modulo $p$ for which $n/p$ belongs to a given arc of the
circle. We prove that the difference from the length of the
arc times the total number of roots is
$O_{F,\eps}(N^{55/56+\eps})$. We may restrict the primes
to a subinterval and a reduced residue class modulo $q$.
If we also prescribe the residue of $n$ modulo $q$, the
expected proportion is the arc length divided by $q$, with
the same error. We can retain a sector and a ray class of
the associated ideal. As an application, for
$1<\beta<\alpha<56/55$, the proportion of $X<n\le2X$ for
which $F(n)$ has a prime divisor between $X^\beta$ and
$X^\alpha$ tends to $\log(\alpha/\beta)$.

We represent a root by a unimodular matrix and cut the
matrix into two factors at a pair of Farey neighbours.
An average over one factor reduces to a complete moment
on a projective line. This gives a Type I estimate
averaged over divisors up to $N^{2/3-\eps}$. Completing on
two lines gives a Type II estimate whenever the two lengths
and their ratio, taken larger over smaller, exceed fixed
positive powers of $N$. The sieve also gives a power saving
with a multiplicative weight such as the Liouville function
on one factor and an arbitrary weight on the other.
\end{abstract}
\tableofcontents
\clearpage
\section{How far does the prime sieve have to see?}\label{sec:question}

The roots of $x^2+1$ modulo $13$ are $5$ and $8$.
Both have a lift in the first half of a period modulo $65$,
and both have a lift in the second half. The four lifts are
\[
  \begin{array}{c|cc}
     & n\equiv 2\bmod 5 & n\equiv3\bmod 5\\ \midrule
    n\equiv 5\bmod13&57&18\\
    n\equiv 8\bmod13&47&8
  \end{array}
\]
To count roots just at prime moduli, we have to remove
products such as $65$. Suppose the two primes are now
both of order $\sqrt N$. If we mark the smaller prime $p$
and sieve the other factor, the first terms of
inclusion-exclusion ask for a count on multiples of $pb$,
where $b$ is small. Even these terms can take us beyond
$\sqrt N$. We shall obtain a power saving for multiples
up to $N^{2/3-\eps}$ and use just the part up to
a constant times $N^{15/28}$ for the prime count.

\subsect{Prime moduli}
Fix $F(n)=an^2+bn+c\in\Z[n]$, with $a>0$ and
$\Delta=b^2-4ac$ nonsquare. Changing the sign of the polynomial
has no effect. Write
\[
 \cR(k)=\{0\le n<k:k\mid F(n)\},\qquad \rho(k)=|\cR(k)|,
 \qquad e_k(t)=\exp(2\pi i t/k).
\]
Here and throughout the elements of $\cR(k)$ are integers.
Let $e=e_1$ and let $p$ denote a prime. Put
\[
              w_h(k)=\sum_{n\in\cR(k)}e_k(hn).
\]
All estimates with $\eps$ hold for every fixed $\eps>0$.

\begin{thm}\label{th:prime}
For $N\ge2$, any interval $I\subset(N,2N]$ and any integer
$1\le |h|\le N^{1/56}$, we have
\begin{equation}\label{eq:prime}
              \abs{\sum_{p\in I}w_h(p)}
                       \ll_{F,\eps} N^{55/56+\eps}.
\end{equation}
For every arc $J\subset\R/\Z$, with either choice at the
endpoints,
\begin{equation}\label{eq:arc}
 \abs{\sum_{p\in I}
    \left(\sum_{n\in\cR(p)}\ind_J(n/p)-|J|\rho(p)\right)}
                       \ll_{F,\eps}N^{55/56+\eps}.
\end{equation}
More generally, for any integer $q\ge1$, $(c_*,q)=1$
and any residue $r_0\bmod q$,
\begin{equation}\label{eq:residues}
 \abs{\sum_{\substack{p\in I\\p\equiv c_*\bmod q}}
   \left(\sum_{\substack{n\in\cR(p)\\n\equiv r_0\bmod q}}
             \ind_J(n/p)-\frac{|J|}q\rho(p)\right)}
                       \ll_{F,\eps}N^{55/56+\eps}.
\end{equation}
Here the residue of $n$ refers to the integer $0\le n<p$.
\end{thm}

For example, on the full dyadic interval the total number of
roots is asymptotic to $N/\log N$, by the prime number theorem
in fixed progressions. Indeed away from the primes dividing
$2a\Delta$, the number of roots at $p$ is one plus the
quadratic character of the field $\Q(\sqrt\Delta)$ at $p$.
Thus \eqref{eq:arc} gives a relative asymptotic even for
arcs of length $N^{-\sigma}$ with fixed $\sigma<1/56$.
In \eqref{eq:residues} we can keep just the roots whose
associated ideal lies in a given class and sector.
We can also prescribe a ray class in the maximal order.
In both cases we use the observed count of the retained
roots in place of $\rho(p)$ (Theorem~\ref{th:sector}). Replacing any of these counts
by a logarithmic integral would require a separate error term.

\begin{cor}\label{cor:divisors}
Fix $1<\alpha<56/55$. For $X\le U<V\le X^\alpha$
and an interval $\cI\subset[X,2X]$ we have, for some
$\delta=\delta(\alpha)>0$,
\begin{equation}\label{eq:divisors}
 \sum_{n\in\cI\cap\Z}\ \sum_{\substack{U<p\le V\\p\mid F(n)}}1
   =\#(\cI\cap\Z)\sum_{U<p\le V}\frac{\rho(p)}p
       +O_{F,\alpha}(X^{1-\delta}).
\end{equation}
For $1<\beta<\alpha$ fixed,
\begin{equation}\label{eq:density}
 \frac1X\#\{X<n\le2X:\exists\ p\mid F(n),\
                  X^\beta<p\le X^\alpha\}
                \longrightarrow\log(\alpha/\beta).
\end{equation}
\end{cor}

There is at most one such prime in \eqref{eq:density}
for each $n$ and all sufficiently large $X$, since
$F(n)\ll_F X^2$. The assertion describes a prescribed
range of primes above $X$. It does not bound the contribution
from larger primes.

\subsect{Weights on the two factors}
Our second result concerns a sum over all factorizations
$k=md$. The weight on $m$ can distinguish the roots on $m$.
When the arguments are clear, we write $\alpha(m,n)$
for $\alpha(m,n\bmod m)$ and likewise for any other
weight on the roots of a factor.

\begin{thm}\label{th:weighted}
Fix $0<\kappa<1$ and $B\ge1$. Suppose $g$ is the indicator
of the primes, or a complex multiplicative function such that
$|g(d)|\le\tau(d)^B$ and $g(p)$ has the same value at
every prime. Let $|\alpha(m,\theta)|\le\tau(m)^B$.
There exists $\eta=\eta(F,\kappa,B)>0$ such that
\begin{equation}\label{eq:weighted}
 \abs{\sum_{\substack{m\le N^{1-\kappa},\ d\in J\\md\in I}}
       \sum_{n\in\cR(md)}
       \alpha(m,n)g(d)e_{md}(hn)}\ll_{F,\kappa,B}N^{1-\eta}
\end{equation}
for any intervals $I\subset(N,2N]$, $J\subset(0,\infty)$
and integers $1\le |h|\le N^\eta$. For $m=1$ alone the explicit
bound is
\begin{equation}\label{eq:multi}
        \abs{\sum_{k\in I}g(k)w_h(k)}
                 \ll_{F,B,\eps} N^{65/66+\eps},
                      \qquad 1\le |h|\le N^{1/66}.
\end{equation}
\end{thm}

Here $\tau(d)$ denotes the number of positive divisors.
Taking $g$ to be the prime indicator and choosing the phases
of $\alpha$ shows that the errors for a prime complementary
factor can be summed in absolute value over $m$ and the
roots on $m$. The estimate includes $m$ close to $\sqrt N$.
Examples with multiplicative $g$ are the Liouville function
$\lambda$, the M\"obius function $\mu$ and the Dirichlet
convolution $\lambda*\mu$.

\begin{cor}\label{cor:weighted}
For $\kappa,B,\alpha(m,\theta),g,J$ as in
Theorem~\ref{th:weighted}, there is $\delta>0$ depending
only on $F,\kappa,B$ such that, for intervals
$\cI\subset[X,2X]$, $I\subset[1,X^{1+\delta}]$,
\begin{multline}\label{eq:weighteddiv}
 \Bigg|\sum_{\substack{m\le X^{1-\kappa},\ d\in J\\ md\in I}}
   \sum_{n\in\cR(md)} \alpha(m,n)g(d)
 \left(\#\{t\in\cI\cap\Z:t\equiv n\bmod md\}
                 -\frac{\#(\cI\cap\Z)}{md}\right)\Bigg|\\
                  \ll_{F,\kappa,B} X^{1-\delta}.
\end{multline}
\end{cor}

For $g=\lambda$ the sign here is that of a factor of the
tested divisor $md$. The sign of $F(t)/(md)$ remains
unobserved. In particular \eqref{eq:weighteddiv} leaves open
the mean of $\lambda(t^2+1)$.
\subsect{Earlier estimates}
Duke, Friedlander and Iwaniec \cite{DFI} proved equidistribution
at prime moduli for negative discriminant. T\'oth
\cite{Toth} proved it for positive discriminant. For negative
discriminant Homma \cite{Homma} gave a discrepancy bound
$O_{F,\nu}((\log N)^{-\nu})$ for each $\nu<8/9$, normalised
by $\pi(N)$ over primes up to $N$, as stated in
\cite[Theorem~2.1]{RSZ}. Musicantov and Zehavi
\cite[Theorem~1.2]{MZ} kept a sector of the corresponding
Gaussian integers for $x^2+1$. The estimate in
\cite[Theorem~1.1]{Sectors} allows a partition by sectors,
classes and residues, with error $O_F(N\log\log N/(\log N)^2)$
for bounded partitions and residue modulus. For a single cell, Theorem~\ref{th:sector} gives a power
saving. One can sum it directly over small partitions,
while \cite{Sectors} bounds the sum even for some much
larger partitions. Power savings for roots at unrestricted
integer moduli have a longer history, going back to
Hooley \cite{Hoo}. For joint statistics in the real case
see also \cite[Theorem~2]{Krishnan}.

For a prescribed divisor see Ngo \cite[Theorem~1.1]{Ngo}
for an estimate in the positive discriminant case. The bound
there saves over direct counting for divisors of size
$N^{1/2-\eps}$ at fixed frequency. The Type I estimate in
this paper is an average over divisors. We compare to
Grimmelt and Merikoski \cite[Theorems~1.4 and 1.5]{GQ}
on setting the scale of their moduli comparable to the
length of their integer interval. In the case of fixed
$x^2+h_0$ with $h_0>0$ squarefree, the displayed estimates
there give Type I up to $N^{1/2-\eps}$ and Type II with the
shorter length between $N^\eps$ and $N^{1/3-\eps}$.
Their Type II estimate takes the shorter coefficient
supported on squarefree numbers. They also obtain estimates
for shorter integer intervals and varying $h_0$. With a fixed polynomial and an intermediate
divisor in one of the variables, \cite[Section~4]{Cut}
handles two arbitrary weights even at equal lengths.
We obtain a power saving with no factorisation condition
on either variable at the cost of a gap between the lengths.

\subsect{Why a projective line occurs}
Here is the lifting step in the example of $65$.
For the root $8$ modulo $13$ use the columns $v=(2,3)^t$,
$z=(1,2)^t$. Then
\[
  \gamma=(v,z)=\begin{pmatrix}2&1\\3&2\end{pmatrix},
  \qquad |z+jv|^2=\frac{(8+13j)^2+1}{13}.
\]
Thus $j\bmod5$ is allowed if the direction of $z+jv$
modulo $5$ is a zero of $x^2+y^2$. The two directions are
$(2:1),(3:1)$. Applying $\gamma^{-1}$ gives $(3:1),(0:1)$,
so the lifts are $47,8$ as in the second row of the table.
We keep the direction as an index, so a coefficient can
select just one of these lifts.

The second row of $\gamma$ gives the fraction $2/3$.
Its neighbours of order two are $1/2$ and $1/1$. They
give a factorisation
\[
 \begin{pmatrix}2&1\\3&2\end{pmatrix}
  =\underbrace{\begin{pmatrix}1&0\\1&1\end{pmatrix}}_{g}
   \underbrace{\begin{pmatrix}2&1\\1&1\end{pmatrix}}_{\delta}.
\]
For a direction $\xi$ belonging to the other modulus, first
form $Y=g^{-1}\cdot\xi$. The last step sends an affine $Y$
to $(Y-1)/(2-Y)$. Its pole is the ratio $2/1$ of the
denominators of the neighbours. With neighbours of a larger
order, many different poles occur. In a high moment in $Y$,
a pole which occurs just once gives cancellation by the Weil
bound. We have to pay for completing the moment to all $Y$.
At a modulus of size $M$, this costs about $\sqrt M$ in
a Type I sum. For Type II we first square to remove an
arbitrary coefficient, and have to complete on two lines,
at a cost of about $M$. The comparison with the number
of available $g$ gives the two different ranges.

Sections~\ref{sec:bases} and \ref{sec:lifts} give the
representation and the lifting rule, including at the bad
primes. Section~\ref{sec:short} handles the smaller factors
by completion of ordinary Kloosterman sums. We make the cut
at Farey neighbours in Section~\ref{sec:farey}. The next
three sections count repetitions of $Y$, estimate complete
moments and derive the bounds with one and two free weights.
Section~\ref{sec:sieve} proves \eqref{eq:prime} and
Section~\ref{sec:weights} proves \eqref{eq:weighted}.
Section~\ref{sec:intervals} passes from the exponential sums
to the counts. Section~\ref{sec:residues} gives the
argument for progressions and sectors.

We use $m\sim M$ for $M\le m<2M$ and $K=MD$ for the
product of the dyadic lengths. The letter $B$ in a bound
by a power of $\tau$ is fixed. Implicit constants may
depend on $F$, fixed divisor exponents and fixed moment
orders. We write $U\ls V$ if $U\ll_\eps K^\eps V$
for every $\eps>0$, using $N$ in place of $K$ when
working on $(N,2N]$. We may consequently absorb fixed
powers of logarithms and of divisor functions on nonzero
integers of size polynomial in the scale.

\section{Representatives counted with their multiplicities}\label{sec:bases}

For an integral binary quadratic form $Q=[A,B_0,C]$ write
$Q(t,u)=At^2+B_0tu+Cu^2$ and
$\br vz=Q(v+z)-Q(v)-Q(z)$. A basis $(v,z)$ will always
have determinant one. We use a finite list $\cQ$ of forms
of discriminant $\Delta$. The following version of the
classical representation by forms will keep track of the
multiplicities in Type I. For the history of this
parametrisation and a generalisation to higher degree
see \cite[Introduction]{Welsh}. Our choice of coordinates
follows \cite[Section~3]{Cut} and \cite[Section~3]{Sectors}.

\begin{lem}\label{lem:basis}
There are a finite list $\cQ$ and nonnegative bounded
Lipschitz functions $\omega_Q$ of unit vectors,
$Q\in\cQ$, with the following properties. We write
$\omega_Q(v)=\omega_Q(v/|v|)$ on nonzero vectors.
On its support we have
\[
      u\gg_F |v|,\qquad Q(v)\gg_F |v|^2,\quad v=(t,u)^t .
\]
For each $d\ge1$ and integer $n_0$ with $d\mid F(n_0)$,
the sum of $\omega_Q(v)$ over $Q\in\cQ$ and integral bases
$\gamma=(v,z)$ with
\begin{equation}\label{eq:basis}
       Q(v)=d,\qquad \br vz=2a n_0+b,\qquad
       Q(z)=aF(n_0)/d
\end{equation}
is one. There are $O_F(1)$ such bases in the supports.
For $d\sim D$ they satisfy
\begin{equation}\label{eq:slope}
       u\asymp\sqrt D,\qquad |t|\ll\sqrt D,\qquad
           \frac{z_2}u=\frac{a n_0}d+O_F(1/D).
\end{equation}
\end{lem}

\begin{proof}
On the oriented basis $(\sqrt d,0)^t,(an_0/\sqrt d,1/\sqrt d)^t$
of a lattice of covolume one the fixed form $[1,b,ac]$
has coefficients given by the three right sides of
\eqref{eq:basis}. Thus it takes integer values on the
lattice, all nonzero off the origin since $\Delta$ is
nonsquare. The length of a shortest nonzero vector is
bounded below in terms of $F$, and bounded above by
Minkowski's theorem. Complete it to an oriented lattice
basis and reduce the other vector along it. The parallel
component has length at most half the first length, the
perpendicular component its reciprocal. The change to
these coordinates and its inverse are bounded. The form
in the new basis has bounded integral coefficients, and
the original basis has integral coordinate columns $v,z$
with $|v|\asymp\sqrt d$. Include rotations of the new
basis by multiples of $\pi/2$. This gives a finite list
without duplicates and a representative with
$u\ge c_0\sqrt d$, $|v|\le C_0\sqrt d$, for some fixed
$c_0,C_0>0$.

Choose a smooth function $0\le\psi\le1$ equal to one for
$w_2\ge c_0$, $|w|\le C_0$ and zero if $w_2\le c_0/2$
or $|w|\ge 2C_0$. For $Q(w)=1$ put
\[
 Z_Q(w)=\sum_{Q'\in\cQ}
   \sum_{\substack{U\in\SL_2(\Z)\\ Q'\circ U=Q}}\psi(Uw),
 \qquad
 \omega_Q(v)=\frac{\psi(w)}{\max(1,Z_Q(w))},
 \quad w=\frac v{\sqrt{Q(v)}}.
\]
Extend the last function by zero where $Q(v)\le0$.
On a compact part of $Q(w)=1$ only a bounded set of $U$
occurs. Indeed complete $w$ by the real column $w_*$ with
$\det(w,w_*)=1$, $\br w{w_*}=0$. The linear system has
determinant of absolute value two. Both this basis and its
inverse are bounded, as are the corresponding ones for
$Uw,Q'$ when $\psi(Uw)\ne0$. Since $U$ takes one basis to
the other it too is bounded. This proves local finiteness
and the asserted Lipschitz property, since the support stays
away from the null directions.

Two solutions of \eqref{eq:basis} differ by such a $U$,
by equality of the three coefficients in their respective
bases. For one solution, every pair $Q',U$ in the sum gives
a solution and each occurs once. The denominator is therefore
common to all solutions and is at least one by construction.
This proves the assertion about the total weight and also the
bound on the number of bases. Finally
$z=(z_2/u)v-(1/u,0)^t$. Taking the polar form with $v$
gives \eqref{eq:slope}.
\end{proof}

\subsect{Reading the finite conditions}
Put $d=Q(v)>0$. For an integral basis the two tests
\begin{equation}\label{eq:finite}
             \br vz\equiv b\bmod 2a,\qquad Q(z)\equiv0\bmod a
\end{equation}
suffice for \eqref{eq:basis} with
$n_0=(\br vz-b)/(2a)$ integral. Indeed the discriminant
identity $\br vz^2-4Q(v)Q(z)=\Delta$ gives the last equation
and $d\mid F(n_0)$. For large $D$, on the support with
$d\sim D$, we can use
\begin{equation}\label{eq:chart}
                0\le n_0<d\qquad\Longleftrightarrow\qquad
                         0< z_2/u<a .
\end{equation}
By \eqref{eq:slope} a disagreement would bound either
$n_0$ or $n_0-d$ in terms of $F$. Then $d$ would divide
one of finitely many nonzero integers $F(j)$, impossible
for large $D$. Also $z_2/u$ is reduced and $u>1$.

For a fixed $Q$ the matrix recovers $d,n_0$. When using
positivity to enlarge a sum over $d,n_0$, we may choose
any one representative from the support for each pair.
In an exact sum we use all of them with the indicated weights.

\section{Reading the root of the other factor}\label{sec:lifts}

Let $\PP_k$ be the set of primitive pairs modulo $k$, up
to multiplication by a unit. Primitivity means that the
entries together with $k$ have greatest common divisor one.
We use $\PP_1$ with one point. Write a pair as $(x:y)$.
A point is affine if $y$ is a unit, in which case we also
denote the point by the coordinate $x/y\bmod k$. Every
primitive column extends to a basis modulo $k$ by Bezout's
identity. In particular two primitive columns have the
same direction if and only if their determinant vanishes
modulo $k$. The group $\SL_2(\Z)$ acts on the left on these
directions. By the Chinese remainder theorem the line is
the product of the lines at the full prime powers, and
\[
           |\PP_k|=k\prod_{p\mid k}(1+1/p).
\]

Put $\cY_k(Q)=\{[w]\in\PP_k:Q(w)=0\bmod k\}$.
Both $|\cY_k(Q)|$ and $\rho(k)$ are $\ll_F\tau(k)$.
Indeed for every prime outside a fixed finite set each
nonempty local condition gives at most two simple roots
and these lift uniquely. For each of the remaining primes
use the two charts $Q(x,1),Q(1,y)$ at its powers.
For a fixed quadratic $Ax^2+B_0x+C$ of discriminant
$\Delta$ use $(2Ax+B_0)^2\equiv\Delta$. At a fixed
prime the number of roots of this square congruence is
bounded uniformly in the exponent. Above the valuation
of $\Delta$ we can remove a fixed power of the prime
and use the bound of two, or four at $2$, for square
roots of a unit. The loss from the affine map is bounded
also. Both outer coefficients of $Q$ are nonzero.

\subsect{Keeping the leading coefficient in the modulus}
Let $k=am$. For a primitive isotropic direction $\xi=[w]$
modulo $k$, choose $v$ with $\det(v,w)=1\bmod k$. Define
\begin{equation}\label{eq:lab}
  T_Q(\xi)= A v_1w_1+B_0 v_2w_1+C v_2w_2+(B_0-b)/2\bmod k .
\end{equation}
The last constant is an integer because the discriminants
coincide. With $w'=s w$ and $v'=s^{-1}v+t w$ for a unit
$s$, the expression changes by $ts Q(w)=0\bmod k$.
These are all the choices, so the residue is well defined.
In an integral basis $(v,w)$ the expression before reduction
is exactly $(\br vw-b)/2$.

Write $\alpha^*(m,\xi)=\alpha(m,\theta)$ if
$T_Q(\xi)=a\theta\bmod am$ with $\theta\in\cR(m)$, and
zero if there is no such $\theta$. Define
\begin{equation}\label{eq:L}
 L_m(Y)=
 \begin{cases}
     e_{am}(hy) &\text{if }Y=(y:1),\quad y\equiv0\bmod a,\\
     0&\text{otherwise}.
 \end{cases}
\end{equation}
\begin{lem}\label{lem:lift}
For a basis $\gamma=(v,z)$ as in \eqref{eq:basis},
\begin{equation}\label{eq:lift}
 \sum_{\substack{n\in\cR(md)\\n\equiv n_0\bmod d}}
       \alpha(m,n)e_{md}(hn)
   =e_{md}(hn_0)
       \sum_{\xi\in\cY_{am}(Q)}
         \alpha^*(m,\xi)L_m(\gamma^{-1}\cdot\xi).
\end{equation}
\end{lem}
\begin{proof}
The classes $n=n_0+dj\bmod md$ are parametrised by
$j\bmod m$. Put $w=z+ajv$. The determinant stays one and
\[
        Q(w)=a F(n)/d,\qquad \br vw=2an+b
\]
using this lift of $n$. Thus the divisibility test is
exactly $Q(w)=0\bmod am$. The directions $(aj:1)\bmod am$
are distinct as $j$ runs modulo $m$, and their images by
$\gamma$ are precisely the directions of the possible $w$.
Conversely an isotropic direction contributing on the right
has a preimage $(aj:1)$ with this unique $j\bmod m$.
Equation \eqref{eq:lab} gives $T_Q([w])=an\bmod am$,
so the weight is correct. Finally $e_{am}(haj)=e_m(hj)$,
as required.
\end{proof}

Neither $a$ nor $d$ was inverted modulo $m$. In particular
\eqref{eq:lift} also counts the lifts when $m$ and $d$
have common prime factors. For $F(x)=x^2+1$ and $m=d=5$,
the only lift with $n_0=2$ is $7\bmod25$ and its label
on $m$ must also be $2$.

\section{Completion for the smaller factors}\label{sec:short}

We use two norms. With $K=MD$, $M,D\ge1$ put
\begin{align}
 \cB_h(M,D)
 &=\sup_{\alpha,\beta}\abs{
     \sum_{m\sim M,\ d\sim D}\ \sum_{n\in\cR(md)}
       \alpha(m,n)\beta(d,n)e_{md}(hn)},\label{eq:B}\\
 \cA_h(M,D)
 &=\sum_{m\sim M}\tau(m)^B\sum_{\theta\in\cR(m)}
   \max_{J\subset [D,2D)}
   \abs{\sum_{d\in J}\ \sum_{\substack{n\in\cR(md)\\
                       n\equiv\theta\bmod m}}e_{md}(hn)}.
                                                         \label{eq:A}
\end{align}
The maximum is over intervals. In \eqref{eq:B} the bounds
on $\alpha,\beta$ are $\tau(m)^B,\tau(d)^B$, respectively,
for a fixed $B\ge1$. We allow empty intervals.
Equivalently in \eqref{eq:A} choose an interval
$J_{m,\theta}$ for each $m,\theta$ and a coefficient
$\alpha(m,\theta)$ with the same bound as before,
and take the supremum of the modulus of the aggregate
sum. This follows by choosing the phases separately.

\subsect{Separating comparisons}
In \eqref{eq:B} a comparison between real data on one side
and real data on the other costs $O(\log(2K))$ for each
use, provided the lists have polynomial length in $K$.
Rank both lists together, ordering ties to implement the
desired inequality. On a cycle of length greater than twice
the number of ranks and at most four times that number,
expand the indicator of the allowed range of rank differences.
At a nonzero centred frequency $j$ its normalised Fourier
coefficient is $O(1/|j|)$ by the geometric series. The
phases separate and the sum of absolute coefficients is
$O(\log(2K))$. This works before grouping any expanded
weights. In particular
\begin{equation}\label{eq:AB}
              \cA_h(M,D)\ll \log^2(2K)\cB_h(M,D).
\end{equation}
One can also restrict the product $md$ to any interval.

\begin{prop}\label{prop:short}
For integers $1\le |h|\le 4K$,
\begin{align}
   K^{-1}\cA_h(M,D)&\ls M^2K^{-1/4}+M|h|/K,\label{eq:shortI}\\
   K^{-1}\cB_h(M,D)&\ls M^{-1/2}+M D^{-1/8}+|h|/K.
                                                       \label{eq:shortII}
\end{align}
\end{prop}

We shall use the following elementary completion. Take
$H\ge 1$, $A_0\ge1$ integral, $u\asymp H$ a positive integer,
and write
\[
           u=u_0 U,\qquad
       p\mid u_0\ \Longrightarrow\ p\mid A_0,\qquad (U,A_0)=1.
\]
Let $c_0$ be a nonzero integer independent of $u$. Assume
$H,A_0,|c_0|$ are polynomially bounded in $K$. Sum over $t$
in an interval in $[-C_0H,C_0H]$ in one residue class modulo
$A_0u_0$, keeping $(t,U)=1$. For the phase
\begin{equation}\label{eq:phaseU}
                 e_U(c_0\ov{A_0u_0}\,\ov t)
\end{equation}
the sum has modulus $\ls\sqrt{U(U,c_0)}$, where bars
denote inverses modulo $U$. For $U=1$ the phase is one.
In fact the progression in $t$ has $O(1+U/A_0)$ terms and
unit step modulo $U$ in the sense of invertibility. Complete
the progression parameter by Fourier expansion modulo $U$.
The sum of absolute normalised coefficients is $O(\log(2U))$,
and an affine change of variable gives Kloosterman sums,
bounded by $\ll\tau(U)\sqrt{U(U,c_0)}$ by the Weil bound
\cite[Lemma~10.4]{May}. By partial summation the same holds
for a weight of bounded supremum and total variation.

The total over the classes and $u$ is bounded by
\begin{equation}\label{eq:complete}
 \sum_{u\asymp H} A_0u_0\sqrt{U(U,c_0)}
 \ls A_0H^{3/2}\prod_{p\mid A_0}(1-p^{-1/2})^{-1}
 \ls A_0H^{3/2}.
\end{equation}
Indeed use $\sum_{U\le Z}(U,c_0)^{1/2}\le Z\tau(|c_0|)$
for fixed $u_0$, by summing over divisors. The product
is $\ll_\eps A_0^\eps$ by separating a fixed set of small
primes.

\subsect{A choice of completion of a column}
For $v=(t,u)^t$ primitive, the second columns $z$ with
$\det(v,z)=1$ have $z_2\equiv\ov t\bmod u$ and
$z_1=(t z_2-1)/u$. When $u>1$ there are exactly $a$
completions with $0<z_2/u<a$, one per translation
class modulo $av$. To work on one class of $t\bmod A_0u_0$,
take $(t,u_0)=1$ as required by primitivity. Choose a residue
for $z_2\bmod A_0u_0$ reducing to $\ov t\bmod u_0$.
This choice is fixed on the class. Combine it with
$z_2\equiv\ov t\bmod U$, for $(t,U)=1$.
Then $z_1\bmod A_0$ is fixed, since division by $u_0$
is exact and $U$ is a unit modulo $A_0$. This particular
column need not satisfy the size restriction. Its $a$
translates by $jv$, $0\le j<a$, give exactly the required
classes modulo $av$.

\begin{proof}[Proof of \eqref{eq:shortI}]
Represent the full modulus $k=md$ by Lemma~\ref{lem:basis},
with $k\asymp K$ and $H=\sqrt K$. Use all the representatives
with their weights. The tests \eqref{eq:finite}, $m\mid k$,
and the root $n\bmod m$ if the tests hold, can be read
modulo $A_0=2am$. On each allowed basis we can replace
$e_k(hn)$ by $e_{au}(h z_2)$ with error $O_F(|h|/K)$
by \eqref{eq:slope}. Even counting $O_F(K)$ bases
separately for every $m$ gives the second term of
\eqref{eq:shortI}.

Use \eqref{eq:chart}. For a fixed $u$ and one class of $t$
as above, take each of the $a$ translates. A further
translation by a multiple of $av$ to meet \eqref{eq:chart}
preserves the finite conditions, the root modulo $m$
when $m\mid k$, and the replacement phase. The part of the
phase modulo $a u_0$ is fixed on the class. The part modulo
$U$ is \eqref{eq:phaseU} with $c_0=2mh$.
The interval restriction $Q(t,u)/m\in J_{m,\theta}$
for the now fixed $\theta$ cuts out at most two intervals in
$t$. The weight $\omega_Q(v)$ has bounded variation there
since $u\asymp H$ and $|t|\ll H$.
Equation \eqref{eq:complete} gives $\ls m K^{3/4}$ for
each $m$, proving \eqref{eq:shortI}.
\end{proof}
\begin{proof}[Proof of \eqref{eq:shortII}]
Now use a single representative of each $d,n_0\in\cR(d)$,
with $H=\sqrt D$. We may take $D$ large, since otherwise
the estimate is trivial. In \eqref{eq:lift} replace
$e_{md}(hn_0)$ by $e_{aum}(h z_2)$ at relative cost
$\ls |h|/K$ in the bound normalised by $K$.
For each form apply Cauchy over $d,n_0$ to remove $\beta$.
The cost in the square is $\ls D$. Enlarge the remaining
sum of squares to all primitive $(t,u)^t$ with $u\asymp H$,
$|t|\ll H$ and all $a$ completions in \eqref{eq:chart}.
The summand is
\begin{equation}\label{eq:shortsquare}
 \abs{\sum_{m\sim M,\ \xi\in\cY_{am}(Q)}
       \alpha^*(m,\xi)e_{aum}(h z_2)L_m(\gamma^{-1}\cdot\xi)}^2.
\end{equation}
This enlargement precedes the expansion of the square.
The terms with $m=m'$ in that expansion cost $\ls MD$.

For $m\ne m'$ and fixed $\xi,\xi'$ put
\[
  l=\lcm(m,m'),\qquad A_0=al,\qquad
                   c_0=h(l/m-l/m')\ne0 .
\]
Affineness of $\gamma^{-1}\cdot\xi$ means that the
determinant of $v$ and a representative of $\xi$ is a
unit modulo $am$. This condition is independent of the
completion $z$. If both images are affine, write $Y,Y'$
for their affine coordinates. A translation $z\mapsto z+jv$
subtracts $j$ from both. Consequently the two divisibility
conditions in \eqref{eq:L} select one of the $a$ completions
if $\xi$ and $\xi'$ have the same reduction modulo $a$,
and none otherwise. Indeed the action modulo $a$ is bijective.
On the selected completion the phase is
\[
        e_{aum}(h W_m)\ov{e_{aum'}(h W_{m'})},
               \qquad W_m=z_2+uY\bmod aum,
\]
with the corresponding definition for $W_{m'}$.
These residues are unchanged by \emph{any} translation
of the second column. We can compute them on the column
chosen above on a class of $t\bmod A_0u_0$.
There $Y$ is fixed modulo $am$, and $z_2$ modulo
$A_0u_0$, so $W_m\bmod amu_0$ is fixed. The same holds for
$W_{m'}$ with its own modulus. Both residues reduce to
$\ov t\bmod U$, giving exactly \eqref{eq:phaseU}
times a constant of modulus one.

By \eqref{eq:complete} each pair costs $\ls M^2D^{3/4}$.
There are $\ls M^2$ pairs, including the directions.
Thus the total of \eqref{eq:shortsquare} is
$\ls MD+M^4D^{3/4}$. Multiplying by the first Cauchy
cost and taking square roots proves \eqref{eq:shortII}.
\end{proof}

\section{Cutting a basis at Farey neighbours}\label{sec:farey}

In the rest of the bilinear argument we use $d\sim D$ for
the modulus represented by a basis $\gamma=(v,z)$.
Choose an integer $R\ge2$ with $R\le c_F\sqrt D$
for a sufficiently small fixed $c_F>0$. By \eqref{eq:slope},
$z_2/u$ is a reduced fraction in $(0,a)$ with denominator
$u>R$. Take its immediate neighbours among the reduced
fractions of denominator at most $R$ in $[0,a]$.
Writing them as $i/l$ and $j/w$, we have
\begin{equation}\label{eq:Farey}
 0\le\frac i l<\frac{z_2}u<\frac j w\le a,\qquad
 lj-iw=1,\quad 1\le l,w\le R,\quad l+w>R .
\end{equation}
For completeness, at order one the consecutive integers
have determinant one. When two neighbours have determinant
one, the column of any fraction strictly between them,
written with denominator first, is a positive integral
combination of their columns. The next fraction inserted
is thus the mediant at order $l+w$. This proves the
assertion by induction and shows conversely that the
conditions identify neighbours.

Factor
\begin{equation}\label{eq:cut}
 \gamma=g\delta,\qquad \delta=\begin{pmatrix}l&i\\w&j\end{pmatrix},
 \qquad g=(jv-wz,-iv+lz).
\end{equation}
Both entries of the second row of $g$ are positive.
Conversely take any such $g\in\SL_2(\Z)$ and any $\delta$
from a pair of neighbours. The slope of the second row of
$g\delta$, second entry over first, is strictly between
the two fractions by positivity. Thus the product determines
$\delta$ and $g$ uniquely.

\begin{lem}\label{lem:families}
Separate $l\le w$ and $l>w$, and use dyadic ranges
$P\le\min(l,w)<2P$ with $P\le R$. In each part,
\eqref{eq:cut} uses families $\cG,\cD$ with
\begin{equation}\label{eq:sizes}
       |\cG|\ll_F G=\frac D{PR},\qquad
       |\cD|\ll_F P^2.
\end{equation}
The ratio $l/w$ has multiplicity $O_F(1)$ in $\cD$.
The family $\cG$ consists of matrices of determinant one
with positive second row and column lengths bounded
by constant multiples of $\sqrt D/P$ and $\sqrt D/R$
in the corresponding order.
\end{lem}
\begin{proof}
The larger denominator exceeds $R/2$ and has $O(P)$
possible values since $l+w>R$. The two denominators
are coprime. They determine $i$ modulo $l$, with
$O_F(1)$ choices for the lift, and determine $j$ once
$i$ is known. The ratio determines the reduced pair.
This gives both assertions about $\cD$.

Write the second row of $g$ as $(x,y)$. Then
$u=lx+wy$ and $x,y>0$, so $x\le u/l$ and $y\le u/w$.
Using $z_1=t z_2/u-1/u$ in \eqref{eq:cut}, the first
row is $(tx/u+w/u,ty/u-l/u)$. This proves the column
bounds. Choose the shorter bounded column first.
It is primitive, and for each choice $V$ there are
$O_F(1+\sqrt D/(P|V|))$ possible other columns since they
differ by integer multiples of $V$. Summing over
$0<|V|\ll_F\sqrt D/R$ gives \eqref{eq:sizes}.
\end{proof}

We will enlarge a family of selected representatives to
$\cG\times\cD$ in a nonnegative sum for Type II. For Type I
we shall use the exact parametrisation. In this case apply
\eqref{eq:finite}, $Q(v)\sim D$ and the weight
$\omega_Q(v)$ to the product. Condition \eqref{eq:chart}
is automatic. Thus the full product with these restrictions
gives all the weighted bases exactly once.

\subsect{Keeping a weight on the direction}
The order of the poles $l/w$ gives a useful order on
$\cD$. Break ties arbitrarily. At fixed $g$, the direction
of $v=g(l,w)^t$ moves monotonically in the upper half-plane
in this order. Indeed its second component is positive and
the determinant of two such columns is $lw'-l'w$. Thus a
function of bounded variation on the upper semicircle
restricts to a sequence of bounded variation on $\cD$.
In particular we can keep $\omega_Q(v)$ exactly, using
partial summation. We show in Section~\ref{sec:moments}
that the resulting maximum over prefixes costs at most
a logarithm.

\section{How often can a direction recur?}\label{sec:counts}

Keep one form $Q$ and one of the families in
Lemma~\ref{lem:families}. An index consists of
$m\sim M$, $\xi\in\cY_{am}(Q)$, $Y\in\PP_{am}$.
For $s=1,2$ take $s$ such indices, with no restriction
between them, and put
\[
  \nu_s=\#\{g\in\cG:g^{-1}\cdot\xi_i=Y_i,\quad 1\le i\le s\}.
\]
Thus $Y_i$ records the direction just before we apply
$\delta^{-1}$ in \eqref{eq:lift}. In sums involving these
indices we count all $m_i,\xi_i,Y_i$ separately.

\begin{lem}\label{lem:collisions}
For $s=1,2$,
\begin{equation}\label{eq:collisions}
          \sum\nu_s\ls M^s G,\qquad
          \sum\nu_s^2\ls M^s G+G^2.
\end{equation}
\end{lem}

\begin{proof}
The first estimate follows by counting $g$ and the
choices of moduli and isotropic directions. For the second,
a pair $g,g'$ in a collision gives a matrix
\[
 T=g'g^{-1}=\begin{pmatrix}p_0&q_0\\ t_0&u_0\end{pmatrix}
\]
fixing every $\xi_i$. For a column $v=(x,y)^t$, put
\[
       D_T(v)=\det(v,Tv)
        =t_0 x^2+(u_0-p_0)xy-q_0y^2.
\]
The homogeneous resultant of $Q,D_T$ is divisible by
every $am_i$. Indeed, modulo $am_i$ change variables by
a determinant-one matrix whose first column represents
$\xi_i$. The two leading coefficients vanish in the new
coordinates, so the Sylvester determinant vanishes there.
The homogeneous resultant is unchanged by the substitution.
One can see the invariance by splitting both quadratics
into linear factors and taking the product of the four
pairwise determinants. This is a polynomial identity, so
also holds in the residue ring.

If the resultant is nonzero, its size is polynomial in $K$
by the column bounds. The divisor estimate gives
$\ls 1$ choices of all the $m_i$. The same bound holds for
the choices of the $\xi_i$, and the $Y_i$ are determined.
This accounts for the term $G^2$.

Otherwise $D_T$ is a rational multiple $\lambda_0 Q$,
including the zero polynomial, by irreducibility of $Q$.
The determinant condition on $T$ now gives
\[
                (p_0+u_0)^2-\Delta\lambda_0^2=4 .
\]
Its eigenvalues are algebraic integers in $\Q(\sqrt\Delta)$
with product one. They and their inverses have modulus
$\ll_F 1+G$ by the bounds on the two columns of $g,g'$.
There are $O_F(\log(2G))$ such units. In an imaginary
quadratic field both conjugates have modulus one. In a real
quadratic field the logarithms of the absolute values form
a discrete subgroup, since bounding the logarithm bounds
both embeddings, hence leaves finitely many algebraic
integers. For each eigenvalue the trace and the possible
values of $\lambda_0$ determine $T$, with at most two choices.
Thus each $g$ has $O_F(\log(2G))$ partners in this case.
Allowing all the moduli and directions gives the term
$M^sG$.
\end{proof}

The use of the resultant before any summation over the
moduli matters. In a collision the two matrices already
determine a single integer which all the moduli must
divide, except for the small stabiliser just counted.

\section{Complete moments and moving quadratic cuts}\label{sec:moments}

For $s=1,2$ use the indices of Section~\ref{sec:counts}.
Define
\[
 \Phi_\delta =
 \begin{cases}
    L_{m_1}(\delta^{-1}\cdot Y_1)&s=1,\\
    L_{m_1}(\delta^{-1}\cdot Y_1)
       \ov{L_{m_2}(\delta^{-1}\cdot Y_2)}&s=2 .
 \end{cases}
\]
For $S\subset\cD$ and weights $|a_\delta|\le1$ put
\[
        W_S=P^{-2}\sum_{\delta\in S}a_\delta\Phi_\delta .
\]
The weights can depend on the moduli and the $\xi_i$,
independently of the $Y_i$. They are fixed throughout a
maximum over $S$. We assume $1\le|h|\le 4K$.

\begin{lem}\label{lem:moment}
Let $r\ge1$ be an integer. If $|S|\le\sigma P^2$, then
\begin{equation}\label{eq:moment}
    \sum |W_S|^{2r}
       \ls M^{2s}P^{-2r}\sigma^r+M^{3s/2}\sigma^{2r}.
\end{equation}
Here the sums over the $Y_i$ are over the full lines.
\end{lem}

\begin{proof}
Expand the power, with $r$ factors and $r$ conjugated
factors. In the first coordinate, on the affine chart
over a prime field the transformation is
\begin{equation}\label{eq:pole}
       \delta^{-1}\cdot y
       =\frac{jy-i}{l-wy}
       =-\frac j w+\frac{1}{w(l-wy)}
\end{equation}
when the denominators are nonzero. Associate to each
$\delta$ its rational pole $l/w$.

If the two lists of $r$ poles agree as multisets,
there are $O_{F,r}(|S|^r)$ tuples since the multiplicity
of a pole is bounded. Trivial estimation of the full sums,
including the choices of moduli and isotropic directions,
gives the first term of \eqref{eq:moment}.

For each remaining tuple let
\[
 E=(2r)!\,ah\prod_{\nu=1}^{2r}w_\nu
   \prod_{\substack{\nu<\nu'\\l_\nu/w_\nu\ne l_{\nu'}/w_{\nu'}}}
              (l_\nu w_{\nu'}-l_{\nu'}w_\nu).
\]
This is a nonzero integer of polynomial size in $K$ for
fixed $r$. We first bound the complete sum in one variable
$Y\in\PP_{am}$ for the tuple. Work at a prime $p\parallel m$
with $p\nmid E$. The Chinese remainder theorem splits
the phase, multiplying the signed sum of \eqref{eq:pole}
by the same nonzero scalar for all the transformations
in this coordinate. The distinct rational poles remain
distinct. Two equal rational poles have identical $l,w$
by coprimality, so the principal parts in
\eqref{eq:pole} agree. At least one simple pole survives
because $p>2r$ and the multisets differ. In the second
coordinate all signs are reversed.

The Weil bound for a rational additive phase gives
$O_r(\sqrt p)$ for the local sum, see for instance
\cite[Lemma~7]{DM}. A simple pole rules out a function
of the form $f^p-f+\mathrm{constant}$. We exclude each
point sent to infinity by any of the transformations,
including those where a pole has cancelled. This removes
at most $2r$ further points. The input at infinity costs
at most one. Divisibility by $a$ in \eqref{eq:L} concerns
only the primes of $a$, all present in $E$.

For the other local sums use the sizes of the lines.
Let $m_{\rm pow}$ be the product of the full powers $p^j\parallel m$
with $j\ge2$ and let $b_2$ be the product of the
$p\parallel m$ with $p\mid E$. The total bound for the
sum in $Y$ is
\[
             \ls \sqrt{m m_{\rm pow} b_2}.
\]
Here and below constants depending on $a$ are allowed,
and a fixed constant to the power of the number of prime
divisors is absorbed in $K^\eps$. The sum of this bound
over $m,\xi$ is
\begin{equation}\label{eq:powerful}
 \ls M^{3/2}
    \sum_{\substack{f\le2M\\f\ \mathrm{powerful}}}f^{-1/2}
    \sum_{b_2\mid |E|}b_2^{-1/2}
 \ls M^{3/2}.
\end{equation}
We counted $O(M/(m_{\rm pow}b_2))$ multiples, used the divisor
estimate for $E$, and wrote each powerful integer, one in
which every prime occurs to exponent at least two, as
$i_1^2i_2^3$. This last sum over powerful integers costs
only a logarithm. Equation \eqref{eq:powerful} applies
independently in each coordinate for the fixed tuple.
The complete sums separate even if $m_1,m_2$ have common
primes, as the two projective variables are independent.
The at most $|S|^{2r}$ tuples now give the second term.
\end{proof}
\subsect{The maximum needed for Type I}
For fixed $g$ we must allow an interval condition on
$Q(g(l,w)^t)$ in the sum over $\delta$. Its two endpoints
can also depend on $m,\xi$. We give the count that keeps
the moment bound unchanged.

\begin{lem}\label{lem:max}
Let $\cS$ be the subsets of $\cD$ of the form
\[
  \{\delta:\ \alpha_1l^2+\alpha_2lw+\alpha_3w^2\le1\},
                       \qquad \alpha_1,\alpha_2,\alpha_3\in\R .
\]
Allow also strict inequalities. For $r\ge3$,
\begin{equation}\label{eq:max}
 \sum\max_{S\in\cS}|W_S|^{2r}
               \ls M^{2s}P^{-2r}+M^{3s/2}.
\end{equation}
This holds also for the difference between two such
indicators in place of $\ind_S$, and with an additional
maximum over prefixes in any fixed ordering of $\cD$.
\end{lem}

\begin{proof}
On $k$ points of $\cD$ the number of distinct subsets
obtained by these conditions is $O((k+1)^3)$. Indeed
each point gives a plane in the space of the three
coefficients. The planes cut out $O((k+1)^3)$ open
regions by adding one plane at a time, since $k$ lines
in a plane form $O((k+1)^2)$ regions. Ties in the
inequality can be included or excluded by a sufficiently
small dilation of the coefficients about the origin.

Use dyadic $B_1=1,2,4,\dots$ up to and including the
first $B_1>P^2$. At each level take a maximal family
in $\cS$ with pairwise symmetric differences of size
greater than $P^2/B_1$. There are
$O_F((B_1\log(2K))^3)$ members. To see this, sample
$\lceil C_F B_1\log(2K)\rceil$ points of $\cD$ uniformly
with replacement, assuming $\cD$ nonempty. For sufficiently
large $C_F$ there is positive probability that the sample
meets every such difference. Indeed each difference has
relative size $\gg_F1/B_1$ and the total number of pairs
is polynomial in $K$ by the region count. The same
count applied to this sample proves the assertion.

Attach each member to one member of the previous level
within distance $2P^2/B_1$ in symmetric difference.
Maximality ensures existence. At the first level attach
all members to the empty set, with cost $O_F(P^2)$
in size. The last level contains all distinct sets.
Each $W_S$ is thus a sum of increments on a path through
the levels. Bound the maximum by the sum of the level
maxima of absolute increments.

At a given level, bound the sum of the $2r$-th powers of
the maximum by summing over the links. For each link
apply \eqref{eq:moment} on the symmetric difference,
with signs and $\sigma\ll_F1/B_1$. The resulting bound is
\[
   \ls M^{2s}P^{-2r} B_1^{3-r}+M^{3s/2}B_1^{3-2r}.
\]
Both powers of $B_1$ are nonpositive. Minkowski over
the $O(\log(2K))$ levels proves \eqref{eq:max}.
The assertion on differences follows by the triangle inequality.

For the prefixes expand their indicators in Fourier series
on the cycle of $|\cD|$ ranks, omitting the empty family.
At each centred frequency $j$ the modulus of the coefficient
is $\ll (1+|j|)^{-1}$ uniformly in the prefix. Apply the
bound just proved with $a_\delta$ multiplied by the character
of the rank at this frequency. Take the triangle inequality
in the $2r$-norm and sum over $j$, at cost $O(\log(2K))$.
In particular partial summation allows any additional
weight of bounded supremum and total variation in this
order, even one selected separately at each index.
\end{proof}

\section{One free weight and two free weights}\label{sec:bounds}

We can now compare the cost of the two completions directly.

\begin{thm}\label{th:forms}
For $M,D\ge1$, $K=MD$, $1\le |h|\le 4K$ and fixed
integers $r$ in the indicated ranges,
\begin{align}
 \frac{\cA_h(M,D)}K
    &\ls \frac{|h|}M+
        \left(\frac{M^{1/2+1/(2r)}}D+\frac1{\sqrt M}
                                           \right)^{1/(2r)}
                       &&(r\ge3),\label{eq:typeI}\\
 \frac{\cB_h(M,D)}K
    &\ls \frac{|h|}M+
        \left(\frac{M^{1+1/r}}D+\frac1M\right)^{1/(4r)}
                       &&(r\ge1).\label{eq:typeII}
\end{align}
\end{thm}

\begin{proof}
In both sums represent $d,n_0$ by Lemma~\ref{lem:basis}
and apply \eqref{eq:lift}. Remove $e_{md}(hn_0)$ at
cost $\ls K|h|/M$, since $0\le n_0<d$. We may take
$M$ sufficiently large and $D\ge \sqrt M$ for Type I,
$D\ge M$ for Type II, by the trivial estimate
$\ls K$ otherwise. Fix a form and make the cut
of Section~\ref{sec:farey}. For the moment let $R$ be
any admissible order and work on a part with smaller
denominator of order $P$. Thus
\[
                        MGP^2=K P/R .
\]

\subsect{A common application of H\"older}
For $s=1$ write $W$ for the maximum in
Lemma~\ref{lem:max}, allowing the difference of the
two cuts. For $s=2$ take $W=|W_{\cD}|$ with unit weights.
For both choices,
\begin{align}
 \sum\nu_s W
 &\le(\sum\nu_s)^{1-1/r}(\sum\nu_s^2)^{1/(2r)}
                                (\sum W^{2r})^{1/(2r)} \notag\\
 &\ls M^s G\left\{(G^{-1}+M^{-s})
              (M^sP^{-2r}+M^{s/2})\right\}^{1/(2r)}.             \label{eq:holder}
\end{align}
This uses \eqref{eq:collisions} and
\eqref{eq:moment} or \eqref{eq:max}. For $r=1$
the first factor on the first line is omitted.

\subsect{One weight}
Use the exact parametrisation, with a choice of
$J_{m,\theta}$ in the equivalent form of \eqref{eq:A}.
Fix the classes of $g,\delta$ modulo $2a$, so
\eqref{eq:finite} is constant. Use the order of $l/w$ for
the prefix maximum in Lemma~\ref{lem:max}.
For fixed $m,\xi,g$ the conditions on $\delta$ still
include $Q(g(l,w)^t)\in J_{m,\theta}$, where $\theta$
is read from $\xi$ by \eqref{eq:lab}. Both endpoints
are positive, so this is a difference of two conditions
in Lemma~\ref{lem:max}. The class of $\delta$ is included
by restricting the family. For $Y=g^{-1}\cdot\xi$,
the sum over $\delta$ with its weight $\omega_Q(v)$ is
$\ll_F P^2 W$ by partial summation, as the variation
is bounded by Section~\ref{sec:farey}. We can take
the maximum before collecting equal indices $m,\xi,Y$.
The remaining weights are bounded by $O_\eps(K^\eps)$.
Thus the contribution, divided by $K$, is
\begin{equation}\label{eq:onecost}
   \ls \frac P R
       \left\{(PR/D+M^{-1})
                        (M P^{-2r}+\sqrt M)\right\}^{1/(2r)}
\end{equation}
by \eqref{eq:holder} with $s=1$.
This expression is nondecreasing in $P$. Indeed bring
$P/R$ inside the power and expand the product.
Take $R$ comparable to $M^{1/(4r)}$, rounding down
and reducing by a fixed factor if necessary. At $P=R$
this gives \eqref{eq:typeI}. The number of dyadic
parts costs a logarithm.

\subsect{Two weights}
Choose one representative per $d,n_0$. On this part
there are $O_F(GP^2)$ representatives by injectivity
at fixed $Q$. Apply Cauchy over them to remove the
second weight. Before expanding, enlarge the
nonnegative sum to
\begin{equation}\label{eq:enlarge}
 \sum_{g\in\cG,\ \delta\in\cD}
  \abs{\sum_{m\sim M,\ \xi\in\cY_{am}(Q)}
       \alpha^*(m,\xi)L_m(\delta^{-1}g^{-1}\cdot\xi)}^2.
\end{equation}
After expansion the sum over $\delta$ for fixed
$m_i,\xi_i,g$ has modulus $P^2 W$ with $s=2$.
Hence \eqref{eq:enlarge} is $\ls P^2\sum\nu_2 W$.
Multiply by the Cauchy cost $\ls GP^2$, take the
square root and divide by $K$. By \eqref{eq:holder}
the bound is
\begin{equation}\label{eq:twocost}
     \ls \frac P R
       \left\{(PR/D+M^{-2})
                         (M^2 P^{-2r}+M)\right\}^{1/(4r)}.
\end{equation}
Again the expression is nondecreasing in $P$.
Now take $R$ comparable to $M^{1/(2r)}$ and evaluate
at $P=R$. Summing the parts proves \eqref{eq:typeII}.
\end{proof}

For example, write $M=K^\theta$. In \eqref{eq:typeI},
$D\ge M^{1/2+c}$ for some fixed $c>0$ whenever
$\theta\le2/3-\kappa$ with $\kappa>0$ fixed. If also
$\theta\ge\kappa$, taking $r$ sufficiently large in terms
of $\kappa$ gives a power saving for small frequencies.
In \eqref{eq:typeII} the analogous condition is
$\kappa\le\theta\le1/2-\kappa$. At $\theta=1/2$ the
factor $M/G$ in \eqref{eq:holder} with $s=2$ explains
why the argument for two weights stops.

\section{Removing products of two primes}\label{sec:sieve}

We prove \eqref{eq:prime}. The sieve follows the use of
Type I and Type II sums by Duke, Friedlander and Iwaniec
\cite{DFI}. Compare the cutoffs in \cite[Section~12]{Sectors}
and the role of pairs of primes near the square root in
Ford and Maynard \cite[Theorems~2.4 and 2.5]{FordMay}.

\subsect{The powers at each length}
Put
\[
       y=N^{1/28},\qquad z=(2N)^{1/3},\qquad U=\sqrt{2N}\,y .
\]
For $1\le |h|\le N^{1/56}$ we will use the estimates
\begin{align}
 &\sum_{b\le U}\tau(b)^B
    \max_{J\ \mathrm{interval}}
     \abs{\sum_{\substack{bj\in I\\j\in J}}w_h(bj)}
                   \ls N^{55/56},\label{eq:sI}\\
 &\abs{\sum_{\substack{y\le b\le z\\bl\in I}}
                   \alpha_b\beta_l w_h(bl)}
                   \ls N^{55/56},\label{eq:sII}
\end{align}
where $|\alpha_b|\le\tau(b)^B$, $|\beta_l|\le\tau(l)^B$.
Both hold for every fixed $B\ge1$.

To check them, cut $b$ and its complementary factor into
dyadic blocks with lengths $M,D$ and $MD\asymp N$.
Write $M=N^\theta$. In \eqref{eq:sI} use \eqref{eq:A}
after taking the triangle inequality over the roots on $b$.
For \eqref{eq:sII} separate $bl\in I$ by the comparison
rule in Section~\ref{sec:short}. The table gives the
exponent of the saving over $N$, apart from $N^\eps$
and the separate errors involving $|h|$.
Constant factors in the lengths affect only the implicit
constants, and we may start or end blocks at the listed
cutoffs.
\[
 \begin{array}{ccl}
 \toprule
  \theta & \text{estimate}&\text{exponent}\\ \midrule
 {}[0,1/28] &\eqref{eq:shortI} &1/4-2\theta\\
 {}[1/28,1/12] &\eqref{eq:shortII}
                  &\min(\theta/2,(1-9\theta)/8)\\
 {}[1/12,1/4] &\eqref{eq:typeII},\ r=1
                  &\min(\theta,1-3\theta)/4\\
 {}[1/4,1/3] &\eqref{eq:typeII},\ r=2
                  &\min(\theta,1-5\theta/2)/8\\
 {}[1/3,15/28] &\eqref{eq:typeI},\ r=3
                  &\min(\theta/2,1-5\theta/3)/6\\ \bottomrule
 \end{array}
\]
Only \eqref{eq:sI} needs the first and last rows.
In each middle row use \eqref{eq:AB} for the first
estimate of the sieve. The minimum $1/56$ occurs in
the second row at $1/28$ and in the last at $15/28$.
In the first two rows the normalised phase errors are
$O(N^{1/28+1/56-1})$ and $O(N^{1/56-1})$ respectively.
In the last three rows they are $O(N^{1/56-\theta})$.
This proves \eqref{eq:sI} and \eqref{eq:sII}.

\subsect{Stopping inclusion-exclusion}
Write $P^-(j),P^+(j)$ for the least and greatest prime
factor with $P^-(1)=\infty$, $P^+(1)=1$.
For $1<y\le z$ let $\cS(y,z)$ be the set of squarefree
$b\ge y$ such that $P^+(b)\le z$ and $b/P^-(b)<y$.
The identity we need is
\begin{align}
  \ind_{P^-(w)>z}
   &=\sum_{\substack{b\mid w,\ b<y\\P^+(b)\le z}}\mu(b)
    +\sum_{\substack{b\mid w\\b\in\cS(y,z)}}\!
             \mu(b)\ind_{P^-(w/b)\ge P^-(b)}.                 \label{eq:stop}
\end{align}
In the full inclusion-exclusion, order the selected primes
in decreasing order. For a selected product at least $y$,
stop at the first product $b\ge y$. The remaining choices
are all subsets of the primes below $P^-(b)$ dividing $w/b$,
which gives \eqref{eq:stop}. If the first selected prime
is at least $y$, it is alone in $b$. Otherwise the stopping
prime is less than $y$. Consequently
\begin{equation}\label{eq:stoptop}
                 b\in\cS(y,z)\quad\Longrightarrow\quad
                    b\le\max(z,y^2).
\end{equation}
For our choices this bound is $z$.

\begin{proof}[Proof of \eqref{eq:prime}]
An integer $k\in I$ with $P^-(k)>z$ has at most two
prime factors with multiplicity. For large $N$ we have
the exact identity
\begin{equation}\label{eq:mark}
 \sum_{p\in I}w_h(p)
  =\sum_{k\in I}w_h(k)\ind_{P^-(k)>z}
    -\sum_{\substack{pw\in I\\z<p\le w}}
                         w_h(pw)\ind_{P^-(w)>z}.
\end{equation}
Each product of two primes is removed once by marking
the smaller one, with the same rule for a square.

Apply \eqref{eq:stop} to $k$ and $w$ in the two sums.
In the terms $b<y$ the factors in \eqref{eq:sI} are
$b$ and $pb$, respectively. Both are at most $U$ since
$p\le\sqrt{2N}$. In the second term $w=bj$ and one keeps
$j\ge p/b$. At fixed $pb$ there are at most $\tau(pb)$
choices of the marked prime. Take the maximum over the
interval separately for each outer factor. This is the
use of the part of \eqref{eq:sI} beyond $\sqrt N$.

In the other terms put $k=bl$ or $pw=bl$. The factor $b$
is in the range of \eqref{eq:sII} by \eqref{eq:stoptop}.
In the first sum separate $P^-(l)\ge P^-(b)$.
In the second write $l=pj$. The conditions that link the
two sides are
\[
            P^-(j)\ge P^-(b),\qquad p/j\le b .
\]
Separate them by the comparison rule, with $(p,j)$ on
the same side. At each frequency of these separations
first sum over $p\mid l$, $p>z$. The resulting weight
on $l$ is bounded by $\tau(l)$. Now \eqref{eq:sII} applies.
The logarithmic losses are absorbed by reducing $\eps$
in the inputs.
\end{proof}

\section{A multiplicative weight and a free factor}\label{sec:weights}

We prove Theorem~\ref{th:weighted}. The proof will
also cover the prime indicator with a free factor.
Use first
\[
             y=N^{1/50},\qquad z=(2N)^{1/3}.
\]
The following two inputs, with any fixed powers of
divisors as weights, save a fixed positive power for
$1\le |h|\le N^\eta$ with $\eta>0$ sufficiently small.
In both the product lies in $I$.

\begin{itemize}
\item Type I with outer factor at most $N^{3/5}$, retaining
an arbitrary interval on the free complementary variable
for each outer factor and root on that factor.
\item Type II with the shorter factor between
$N^{\min(\kappa,1/50)}$ and $2N^{9/20}$, with arbitrary
weights on the two factors and their respective roots.
\end{itemize}
Indeed for Type I use \eqref{eq:shortI} up to $N^{1/20}$,
then \eqref{eq:typeI} with $r=4$.
For Type II use \eqref{eq:typeII} with $r=6$, since
$(2+1/6)9/20<1$. Separate the product interval as in
Section~\ref{sec:short}. All fixed logarithmic costs
can be absorbed in the choice of $\eta$.

Type II gives \eqref{eq:weighted} directly if
$y\le m\le N^{9/20}$ or $m>N^{11/20}$.
At the latter end $d\ge N^\kappa$ and $d\le2N^{9/20}$.
Hence we have only
\begin{equation}\label{eq:remain}
    m<y\quad\text{or}\quad N^{9/20}<m\le N^{11/20},
                  \qquad d>z
\end{equation}
for large $N$. Write $d=uv$, where $u$ consists of
the full powers of primes at most $z$ dividing $d$.
The letter $u$ here is independent of the earlier
coordinate of a column.

\subsect{When the small primes reach $y$}
Assume $u\ge y$. The prime indicator vanishes.
For multiplicative $g$, take the primes of $u$ with
repetition in decreasing order, stopping at the first
product $b\ge y$. With $p=P^-(b)$ and $d=bc$ we have
\[
 y\le b\le z,\qquad P^+(b)\le z,\qquad b/p<y,\qquad
 q(c):=\max(\{1\}\cup\{q\le z:q\text{ prime},\ q\mid c\})
                                  \le p .
\]
These conditions determine the split uniquely, by the
order and the first crossing of $y$. The upper bound
follows as in \eqref{eq:stoptop}. If $q(c)<p$ we have
$g(d)=g(b)g(c)$. For equality take
$i=v_p(b),j=v_{q(c)}(c)$ in $O((\log N)^2)$ possible ways.
Then
\[
             g(d)=g(b/p^i)g(p^{i+j})g(c/q(c)^j).
\]
Attach the middle factor, of size $O_B((\log N)^B)$,
to $b$. This procedure does not divide by any value of
$g$. Compare \cite[Proposition~16.1]{Sectors}.

Separate the comparison involving $q(c)$, and the interval
on $bc$, with $b$ on one side and $(m,c)$ on the other.
At fixed $l=mc$ first sum over $m\mid l$. The weight on
$m$ can be read from the root on $l$ by reduction, even
if $m,c$ are not coprime. The resulting weight is bounded
by a fixed power of $\tau(l)$ up to logarithmic factors.
Apply Type II to $b,l$.

\subsect{At most two remaining primes}
For $u<y$ we have $v>N^{1-11/20-1/50}>z$ in
\eqref{eq:remain}. There are at most two prime factors
of $v$ with multiplicity. For $m>N^{9/20}$ there is
just one, as $v\le2N^{9/20}<z^2$. For the other range put
\[
              H(v)=\sum_{\substack{p\mid v\\z<p,\ p^2\le v}}1 .
\]
On these rough $v$, it is zero for a prime and one
for a product of two primes. We can take $H(v)=0$
throughout the range $m>N^{9/20}$. The prime indicator
on $d$ is $\ind_{u=1}(1-H(v))$. For multiplicative $g$,
if $g(p)=c_g$, use
\[
                    g(u)\big(c_g+(c_g^2-c_g)H(v)\big)
\]
in place of $g(d)$. This is exact except possibly at
$v=p^2$. Here $m,u<y$. Even counting all the squares
with these two factors costs
$\ls \sum_{m,u<y}\sqrt{N/(mu)}\ll \sqrt N y$.

Keep $P^+(u)\le z$. In the terms with $H(v)$ write
$v=pw$, $z<p\le w$, and in the unmarked terms write
$v=w$. In both cases enforce $P^-(w)>z$ by
\eqref{eq:stop}. The terms with $b<y$ have free
variable $j=w/b$. The respective outer factors are
\[
       mub\le N^{11/20}y^2=N^{59/100},\qquad
       mupb\le \sqrt{2Nmu}\,y\le \sqrt{2N}\,y^2
\]
without and with a mark. In the marked case we used
$m,u<y$ and $p\le w$. Both outer factors are within
the Type I range. Each has at most a fixed divisor power
of decompositions. For a fixed decomposition all the
conditions on $j$, including $d\in J$ and the comparison
$bj\ge p$ when present, specify an interval.
Read $\alpha(m,n)$ by reduction of the root on the
outer factor. Take the triangle inequality over the
decompositions and then the interval maximum for each
outer factor and root.

When $b\in\cS(y,z)$ take $b$ as the short variable in
Type II, with $l=muj$ or $l=mupj$ as the complementary
factor. The comparison $P^-(j)\ge P^-(b)$, the interval
on $d$ and the condition $p/j\le b$ if present separate
as before. All other data are on one side or the other.
Group the decompositions of $l$ and apply Type II.
This proves \eqref{eq:weighted}.

\subsect{The exponent for a single multiplicative weight}
For \eqref{eq:multi} take $m=1$ and now $y=N^{1/33}$,
keeping $z=(2N)^{1/3}$. The same argument uses Type II
on $[y,z]$ and Type I up to
$\sqrt{2N}\,y^{3/2}=\sqrt2\,N^{6/11}$.
Indeed the marked outer factor satisfies
$upb\le\sqrt{2Nu}\,y$. Apply the table in
Section~\ref{sec:sieve}, replacing the endpoint $1/28$
by $1/33$ and $15/28$ by $6/11$. The second and last
rows now reach $1/66$, and all the other savings suffice
for the asserted range of $h$. This completes the proof.

\section{From the root to an integer interval}\label{sec:intervals}

For moving intervals compare the Erd\H{o}s--Tur\'an
inequality of Martin and Sitar \cite[Theorem~1.2]{MS}.
We give the passage for both moving endpoints and signed
weights. Throughout this section $k\in(N,2N]$.
For each $k$ use weights $a(k,n)$ on $n\in\cR(k)$.
Write $T_h$ for the sum of $a(k,n)e_k(hn)$ on an interval
of $k$ and $T_h^+$ for the analogous sum with a given
majorant $a^+(k,n)\ge |a(k,n)|$. Suppose, uniformly on all such intervals, that
\[
           |T_h|+|T_h^+|\ll E\quad(1\le |h|\le H),
           \qquad T_0^+\ll A_0 .
\]
The superscript refers only to the weights.

\begin{lem}\label{lem:smooth}
Let $H\ge2$ and $H^{-1}\le\omega<1/10$.
Consider an interval with endpoints
$s_i(k)=C_i+B_i/k$, $i=0,1$, in increasing order for
each $k$, and with $|B_i|\le Z$. Periodise its indicator
by summing over integer translates, and subtract its
length. For either convention on the endpoints the
weighted sum of this difference at $n/k$ is
\begin{equation}\label{eq:smooth}
          \ll_j A_0\big(\omega+(H\omega)^{-j}\big)
                 +E\big(\log(2H)+HZ/N\big)
\end{equation}
for every fixed integer $j\ge1$.
\end{lem}

\begin{proof}
Use a nonnegative smooth kernel supported on
$[-\omega,\omega]$ of integral one obtained by rescaling
a fixed kernel. Smooth the real interval and periodise.
The error at a point is bounded by the sum of two
periodised endpoint indicators of radius $\omega$.
Majorise each by the convolution with the same kernel
of an interval of radius $2\omega$ at that endpoint,
then periodise. These majorants have total integral
$8\omega$. Apply them with $a^+$ as weight.

Apart from the constant coefficient, each of the three
smoothed functions has Fourier coefficients which are sums
of a bounded number of terms
\[
              c_h e(-hB_i/k),\qquad
       |c_h|\ll_j |h|^{-1}(1+|h|\omega)^{-j}.
\]
This follows by integrating the indicator and taking the
Fourier transform of the kernel. The tail above $H$
costs $O_j(A_0(H\omega)^{-j})$. The factor depending on
$k$ has variation $O(|h|Z/N)$. Partial summation over
$k$, followed by summation over $h$, proves the bound.
\end{proof}

\begin{proof}[Proof of \eqref{eq:arc} and Corollary~\ref{cor:divisors}]
Take $a(k,n)=a^+(k,n)$ to be the indicator that $k$ is prime,
so $A_0\ll_F N$ and \eqref{eq:prime} gives
$E=N^{55/56+\eps}$. For a fixed arc take $Z=0$,
$H=\lfloor N^{1/56}\rfloor$, $\omega=N^{\eps'}/H$ with
$\eps'>0$ arbitrarily small. For large $j$ the result is
\eqref{eq:arc} after adjusting $\eps$.

For a nonempty integer interval
$\cI\cap\Z=\{B_0+1,\ldots,B_1\}$, periodise
$(B_0/k,B_1/k]$. Its value at $n/k$ is exactly the
number of integers in this interval of integers congruent
to $n\bmod k$. Its integral is $(B_1-B_0)/k$.
Subdivide the prime range starting at $U$ into dyadic
pieces truncated at $V$, so $X\le N\le X^\alpha$.
Choose $\delta_0>0$ with $4\delta_0<1-55\alpha/56$.
Set
\[
              H=\lceil N X^{2\delta_0}/X\rceil,\qquad
              \omega=X^{\delta_0}/H.
\]
We have $H\le N^{1/56}$ for large $X$ and
$N\omega\le X^{1-\delta_0}$. Take $Z=3X$ in
\eqref{eq:smooth}. The last term there is
$\ll X^{55\alpha/56+\alpha\eps+2\delta_0}$.
Choose $\eps$ small and $j$ large, and sum over pieces.
This gives \eqref{eq:divisors} with $\delta=\delta_0/2$.
For \eqref{eq:density} use the observation about uniqueness
after the corollary and partial summation of the prime
number theorem in fixed progressions to get
\[
              \sum_{X^\beta<p\le X^\alpha}\frac{\rho(p)}{p}
                         =\log(\alpha/\beta)+o_F(1).
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:weighted}]
Take $\eta$ from \eqref{eq:weighted} with $\kappa/2$ in
place of $\kappa$, decreasing it to at most $1/10$.
Choose $0<\delta<\min(\kappa,\eta)/20$.
For $k=md<X^{1-2\delta}$ use the bound of one on each
discrepancy, giving a total $\ll_\eps X^{1-2\delta+\eps}$.
One can also discard $k=1$ separately.

For the other dyadic pieces, $X^{1-2\delta}/2\le N\le
X^{1+\delta}$ and $m\le X^{1-\kappa}$ implies
$m\le N^{1-\kappa/2}$. Apply Lemma~\ref{lem:smooth}
with the same moving interval as above and
\[
      a(k,n)=\sum_{\substack{md=k,\ m\le X^{1-\kappa}\\d\in J}}
                            \alpha(m,n)g(d).
\]
For the positive majorants in its proof take the sum of
the absolute values of the individual summands here,
which dominates $|a(k,n)|$. It has the required Fourier
bound by \eqref{eq:weighted} with $|\alpha|,|g|$.
Thus we may use $E=N^{1-\eta}$, $A_0\ll_\eps N^{1+\eps}$.
Set $H=\lceil X^{3\delta}\rceil\le N^\eta$ and
$\omega=X^{-5\delta/2}$. The first term of
\eqref{eq:smooth} is $\ll_\eps X^{1-3\delta/2+2\eps}$
for large enough $j$, and the second is
\[
        \ll X^{1+\delta-\eta}\log X+
                       X^{1+3\delta-(1-2\delta)\eta}.
\]
Both bounds allow summation over the dyadic pieces,
which proves \eqref{eq:weighteddiv}.
\end{proof}

One further case follows with an explicit range. In
\eqref{eq:divisors} sum over integers $U<k\le V$
with the weight $g(k)$ on both sides. By \eqref{eq:multi}
and its version with $|g|$, the same argument works
for any fixed $1<\alpha<66/65$ and with $\delta$
depending on $\alpha$. Thus it applies with the sign
$\lambda(k)$ to divisors $k>X$ of the quadratic value.

\section{Prescribing residues and a sector}\label{sec:residues}

For $x^2+1$ we can, for example, keep only the roots
whose Gaussian prime ideal $(p,n-i)$ has a generator of argument
between $0$ and $\pi/8$. The next result keeps this
information together with the two residue conditions.
We first recall the coordinate of \cite{Sectors}.

Set $\varpi=(-b+\sqrt\Delta)/2$, $\mathcal O=\Z[\varpi]$,
using the positive real or positive imaginary square root,
and $L=|2a\Delta|$. For $(k,L)=1$ and $n\in\cR(k)$ put
\[
           \mathfrak a(k,n)=(k,an-\varpi)\subset\mathcal O .
\]
This ideal has index $k$ by evaluation at $an$. It is
invertible, since its product with its conjugate is
$k\mathcal O$. Indeed $(an-\varpi)(an-\ov\varpi)=aF(n)$,
and $2an+b$ is a unit modulo $k$ by the discriminant
identity. For $k=md$,
\begin{equation}\label{eq:idealproduct}
       \mathfrak a(k,n)=\mathfrak a(m,n)\mathfrak a(d,n).
\end{equation}
In fact the product contains $k$ and $(an-\varpi)^2$.
The quadratic equation for $an-\varpi$ then gives
$(2an+b)(an-\varpi)$, hence $an-\varpi$ itself.
The product is contained in $\mathfrak a(k,n)$ by its generators.

In a narrow ideal class fix a representative $\mathfrak b$.
Write $\mathfrak a=\zeta\mathfrak b$ with $\zeta$ totally
positive in the real case. For $\Delta<0$ take the argument
of $\zeta$ modulo $2\pi/|\mathcal O^\times|$. For
$\Delta>0$ take $\log(\zeta/\ov\zeta)$ modulo
$2\log\epsilon_0$, where $\epsilon_0>1$ generates the totally
positive units in the chosen embedding. In each case divide
by the period to obtain a point of $\R/\Z$, well defined
since a change of multiplier is by a unit. A sector is an
arc in this circle. We use only the usual finiteness of
the narrow class group of an order and the quadratic unit
theorem, as in \cite[Section~13]{Sectors}.

A further finite condition uses the maximal order
$\mathcal O_{\max}$ of $\Q(\sqrt\Delta)$. Recall that two ideals
prime to $q$ have the same narrow ray class modulo
$q\mathcal O_{\max}$ if their quotient has a totally positive
generator congruent to one modulo $q$ at the primes above
$q$. Positivity is required only at real places.

\begin{thm}\label{th:sector}
The estimate \eqref{eq:residues} holds with $\cR(p)$
replaced by the roots with $(p,L)=1$ and $\mathfrak a(p,n)$
in a given narrow class and sector, and $\rho(p)$ replaced
by their number. We may also prescribe the narrow ray class
of $\mathfrak a(p,n)\mathcal O_{\max}$ modulo $q\mathcal O_{\max}$.
The bound is uniform in all choices.
\end{thm}

For a fixed $q$ one can sum over the reduced prime
classes, the root residues and the finitely many narrow
classes of $\mathcal O$. In particular one obtains
discrepancy $O_{F,q,\eps}(N^{55/56+\eps})$ for $n/p$
in any fixed ray class, relative to its observed count.
Na \cite[Theorem~2.1 and Corollary~2.2]{Na} studied this
question for $36n^2+6n+1$ and obtained $o(N/\log N)$
for fixed nonzero frequency and fixed ray character.
In that case $\varpi=6\omega$, $\omega=(-1+\sqrt{-3})/2$,
and the extended ideal at $p>3$ is $(p,6n-\omega)$.
Any fixed integral ideal modulus divides $q\mathcal O_{\max}$
for a suitable fixed $q$. Thus our result gives a power
saving also for those Weyl sums by partial summation in
$n/p$ and finite linear combination, followed by dyadic
summation. This does not evaluate the number of primes in
a ray class to power accuracy.

\subsect{Reading a sector in both estimates}
At fixed classes of two ideals, the coordinate of their
product is the sum of their coordinates plus a constant.
Thus in Type II the restriction in Theorem~\ref{th:sector}
can be separated, by \eqref{eq:idealproduct} and the
comparison rule in Section~\ref{sec:short}. Indeed after
choosing representatives of the two coordinates in $[0,1)$
there are a bounded number of interval tests on their sum.

In Type I we need the weight on the column itself,
as in \cite[Section~10]{Sectors}.
For a basis in \eqref{eq:basis} with $d$ prime to $L$,
the form is primitive, since its content divides $d$ and
$\Delta$. Write
\[
   \eta_Q=(B_0-\sqrt\Delta)/2,\qquad
   \mathfrak b_Q=\Z A+\Z\eta_Q,\qquad
   \alpha_Q(v)=At+\eta_Q u .
\]
Here $\mathfrak b_Q$ is an ideal as $\Z[\eta_Q]=\mathcal O$
and $\eta_Q\ov{\eta_Q}=AC$. The product of this ideal with
its conjugate is $A\mathcal O$ by primitivity. Taking the
norm and using $\det(v,z)=1$ gives
\[
 \alpha_Q(v)\ov{\alpha_Q(v)}=Ad,\qquad
 \frac{\alpha_Q(z)}{\alpha_Q(v)}
        =\frac{2an_0+b-\sqrt\Delta}{2d},\qquad
 \mathfrak a(d,n_0)=\frac{d}{\alpha_Q(v)}\mathfrak b_Q .
\]
The last equality uses the integral basis $v,z$ to express
the two generators. The multiplier has norm of sign
$\operatorname{sgn} A$, fixed also when $A<0$.
Its ratio to any one such multiplier can thus be made
totally positive by a change of sign in the real case.
This fixes the narrow class for the form.

On the support of $\omega_Q$ the angle is a function of
the direction of $v$ since $d/\alpha_Q(v)=\ov{\alpha_Q(v)}/A$.
The support is contained in a finite union of compact arcs
away from the null directions. On each, the angle before
reduction has bounded range up to translation and is
monotone. For the argument this follows from the invertible
real linear map to $\C$, and for the logarithm from the ratio
of two independent real linear forms. Thus the product of
$\omega_Q$ and any sector indicator has uniformly bounded
variation on the semicircle. This remains true for a sector
translated by the coordinate of $\mathfrak a(m,\theta)$
at fixed $m,\theta$.

\subsect{The ray condition}
Use character orthogonality in the finite narrow ray class
group. The coefficients in the expansion of a single
class indicator have sum of absolute values one. In Type II
each character separates without loss by \eqref{eq:idealproduct}.
In Type I the value at $\mathfrak a(d,n_0)\mathcal O_{\max}$
for $(d,qL)=1$ is fixed by $Q$, the column $v\bmod q$
and, in the real case, the sign of the first embedding
of $d/\alpha_Q(v)$. To see this compare two columns
$v,v'$ with the same data. The quotient of the multipliers
is totally positive when required. Moreover
\[
 \frac{\ov{\alpha_Q(v)}}{\ov{\alpha_Q(v')}}-1
    =\frac{\ov{\alpha_Q(v-v')}\alpha_Q(v')}{A Q(v')}
                    \in \frac q{Q(v')}\mathcal O .
\]
Indeed $\ov{\mathfrak b_Q}\mathfrak b_Q=A\mathcal O$ and
$v-v'$ is divisible by $q$. Hence the quotient is congruent
to one locally as required. Split into the two signs when
needed, leaving the sign indicator with the sector weight.
It too has bounded variation. This keeps the congruence
even if changing a multiplier's sign would alter its
residue.

\subsect{Two residue tests from one fraction}
For $k\equiv c_*\bmod q$ and $0\le n<k$ put
\[
          y=\frac{(\ov q_k n\bmod k)}{k}\in[0,1),
\]
where $\ov q_k$ is an inverse of $q$ modulo $k$.
Then $\{qy\}=n/k$ and $n\equiv -c_*\lfloor qy\rfloor\bmod q$.
For $J$ contained in $[0,1)$ the two conditions on $n$
in \eqref{eq:residues} are precisely
\[
     y\in(j+J)/q,\qquad
       0\le j<q,\qquad j\equiv-r_0\ov{c_*}_q\bmod q .
\]
An arc crossing zero requires at most two such intervals.
When $q>N^{1/56}$ the count is $\ll_F 1+N/q$ trivially.
It therefore suffices by Lemma~\ref{lem:smooth} with $Z=0$
(applied at $y$) to prove \eqref{eq:prime} with
\[
  w_h(k)\quad\text{replaced by}\quad
  \ind_{k\equiv c_*\bmod q}\!
        \sum_{n\in\cR(k)}\chi(k,n)e_k(h\ov q_k n),
                  \qquad 1\le q\le N^{1/56}.
\]
Here $\chi$ is either one or the class and sector indicator
of Theorem~\ref{th:sector} times a narrow ray character on
the extended ideal. In the latter case set $\chi=0$ when
$(k,L)>1$. Only the values in the indicated progression
are used. Taking the trivial character also bounds the
sums with absolute weights.

\begin{proof}[Proof of \eqref{eq:residues} and Theorem~\ref{th:sector}]
We check the five rows of the table in Section~\ref{sec:sieve}
with this replacement. The sieve identities are unchanged.
In \eqref{eq:lift} the contribution of the lift $n=n_0+dj$
now uses
\begin{equation}\label{eq:twist}
 e_{md}(h\ov q_{md}n)=
   e_{qmd}(h n_0)e_q(-h\ov{c_*}_q n_0)e_m(h\ov q_m j).
\end{equation}
Indeed $q\ov q_{md}+md\ov{c_*}_q$ is one modulo both $q$
and $md$, and $\ov q_{md}$ reduces to $\ov q_m$ modulo $m$.
In $L_m$ replace $h$ by $h\ov q_m$, writing $L_{m,q}$
for the result. This is well defined since the allowed
affine coordinate is divisible by $a$. The complete
moment applies without changing $E$ in its proof.
The extra factor in the additive character is a unit
at each good prime and is common to all the poles in a
coordinate.

\subsect{The middle three rows}
Here use Type II. Absorb the second factor on the right of
\eqref{eq:twist} into the weight on $d,n_0$. For fixed
$d$ coprime to $q$ we have $m\equiv c_*\ov d_q\bmod q$.
After Cauchy, enlarge the square by summing the squares
over all reduced classes for $m$ before enlarging the
family of bases. After expansion this leaves just
\[
           (mm',q)=1,\qquad m\equiv m'\bmod q
\]
on the pair, with no factor $q$. Thus the third and fourth
rows apply directly, dropping $e_{qmd}(hn_0)$ at the
same cost as before.

In the second row, replace this last phase by
$e_{auqm}(h z_2)$ using \eqref{eq:slope}. For the pair
$m\ne m'$ in the proof of \eqref{eq:shortII} use
$A_0=aql$ and $c_0=h(l/m-l/m')$ in \eqref{eq:phaseU}.
The integer $c_0$ is independent of the prescribed residue.
To check the translation rule, take the selected
completion modulo $av$. Under $z\mapsto z+av$ the
factor $e_{auqm}(h z_2)L_{m,q}(\gamma^{-1}\cdot\xi)$
is multiplied by
\[
          e_{qm}(h)e_m(-h\ov q_m)=e_q(h\ov m_q).
\]
The two multipliers cancel in the pair. Thus we can
use the selected translate of the column fixed modulo
$A_0u_0$ in Section~\ref{sec:short}. Its choice modulo
$av$ is fixed on the class by the two divisibility
tests. The phases at primes of $A_0$ are fixed and
the $U$-component is exactly \eqref{eq:phaseU}.
The off-diagonal term $M D^{-1/8}$ consequently costs
an additional $q^{1/2}$ by \eqref{eq:complete}, while
$M^{-1/2}$ stays unchanged. The saving on this first
term is at least $1/32-1/112>1/56$.

\subsect{The first row}
Represent $k=md$ itself and use the replacement phase
\[
          e_{auq}(h z_2)e_q(-h\ov{c_*}_q n)
\]
by reciprocity and \eqref{eq:slope}. It is invariant
under translation of $z$ by $av$ since $n$ changes by $k$.
Use $A_0=2amqL$ to fix the finite data, including $n$
modulo $q$, before the final translation into the chart.
The numerator in \eqref{eq:phaseU} is now $2mhL$.
The ray character on the ideal for $k$ is fixed after
splitting by sign. The sector and sign restrictions
have bounded variation in $t$ at fixed $u$. The only
extra cost in \eqref{eq:shortI} is a factor $q$ on
$M^2K^{-1/4}$, which suffices since
$1/4-2/28-1/56>1/56$.
\subsect{The last row}
Use the exact parametrisation for $d$, with $r=3$,
$R\asymp M^{1/12}$ and $M\gg N^{1/3}$. Drop the first
factor in \eqref{eq:twist} at cost $\ls N |h|/M$.
For $P<q$, sum trivially. Each product $g\delta$ fixes $d$. There are $O(M/q)$
possible $m$. The contribution divided by $K$ is
$\ls P/(qR)\le 1/R\ll N^{-1/36}$.

Suppose $P\ge q$. For each class $t_0$ of $m\bmod q$
and each reduction $g_0$ of $g\bmod 2aqL$ we can impose on
$\delta$ all the finite conditions, including
\[
             Q(g_0(l,w)^t)\equiv c_*\ov{t_0}_q\bmod q .
\]
They also determine the second factor in \eqref{eq:twist}
and, for each sign, the ray character on the ideal for
$d$ as weights on $\delta$. Use zero on residue and sign
combinations that never occur. There are $O_F(q^3)$ choices of
$g_0$, since the first column modulo $2aqL$ is primitive
and there are $2aqL$ second columns giving determinant one.
The restricted family $\cD(t_0,g_0)$ has size $\ls P^2/q$.
Indeed a unit value of $Q\bmod q$ allows $\ls q$ vectors.
Each is primitive, so for each projective direction it
suffices to count square roots of a unit, $\ls 1$ choices.
The matrix $g_0$ is invertible. Each of $l,w$ ranges over
an interval of length $O(P)$ by \eqref{eq:Farey}, and the
multiplicity at fixed $l,w$ is bounded.

For fixed $t_0,g_0$ apply Lemma~\ref{lem:max} to this
family, still dividing by $P^2$ in $W_S$, and restrict
$m$ to its prescribed class. The sixth moment of the
maximum is
\begin{equation}\label{eq:sparse}
              \ls (M^2/q)P^{-6}q^{-3}+M^{3/2}q^{-6}.
\end{equation}
In detail, in the proof of Lemma~\ref{lem:moment}
the matching tuples cost $\ls M^2/q$ each before
normalisation, since there are $O(M/q)$ moduli. For the
other tuples use \eqref{eq:powerful} over all moduli for
each fixed tuple. In the proof of Lemma~\ref{lem:max}
use symmetric differences of size
$|\cD(t_0,g_0)|/B_1$ as the separation at level $B_1$,
skipping empty families and taking the last level beyond
the family size. This gives $\sigma\ls 1/(qB_1)$
in the moment for each link, with the same bound on the
number of links. The prefix argument is unchanged.
This proves \eqref{eq:sparse}.

For each $m,\xi,Y$ take also the maximum over $g_0$
before collecting equal indices. Sum \eqref{eq:sparse}
over the $O_F(q^4)$ pairs of classes to obtain
$\ls M^2 P^{-6}+M^{3/2}$ as in \eqref{eq:max}.
The factor $1/q$ on the matching tuples is essential here.
At fixed $g,m,\xi$ the sign and sector weights are
handled by the prefix maximum. The class, angle and
character on $m$ are read from the root in \eqref{eq:lab}. Now \eqref{eq:holder} and
\eqref{eq:onecost} apply without loss, giving the last
row and completing the proof.
\end{proof}

\subsect{Assistance and verification}
OpenAI Codex (GPT-6) provided substantial assistance with the
mathematical investigation, proofs, drafting, literature
search, internal reviews and programming. No part is
claimed to have been verified and understood by a human.
The file \texttt{Neighbors.lean} checks selected algebraic
identities, the mass and size bound for a stopped recursion
and rational inequalities for the exponents. We used Lean
4.35.0 with Mathlib commit \texttt{56a005855ea1}.
The file \texttt{neighbors\_checks.py} tests finite examples
of the lifts, phases, Farey factorisation, sieve and savings.
These checks do not verify the analytic estimates or the
prime-modulus theorem.

\Needspace{10\baselineskip}
\begingroup
\fontsize{10.5pt}{13pt}\selectfont

\endgroup

\end{document}